\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Rational limits for the achromatic number of Cartesian products of complete graphs},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\achr}{\operatorname{achr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\N}{\mathbb{N}}

\newcommand{\lean}[1]{\texttt{#1}}

\title{Rational limits for the achromatic number of Cartesian products of complete graphs}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
For integers $p \ge 1$ and $q \ge 0$, let $\achr(K_p \square K_q)$ denote the achromatic number of the Cartesian product of the complete graphs $K_p$ and $K_q$ (equivalently, for $q \ge 1$, the achromatic index of $K_{p,q}$). Hor\v{n}\'ak conjectured that for every $p \ge 1$, the limit $\lim_{q \to \infty} \achr(K_p \square K_q)/q$ exists and is a rational number. We prove this conjecture in the stronger additive form $|\achr(K_p \square K_q) - F(p)\,q| \le C_p$ for all $q \ge 0$, where $F(p)$ is the maximum total weight of a nonnegative fractional matching supported on a pairwise-intersecting family of nonempty subsets of $[p]$ with unit row sums. We show that $F(p)$ is a rational number attained at a vertex of the linear program, establish the upper bound $\achr(K_p \square K_q) \le F(p)\,q + 2^p p^2$ by counting colors with disjoint row supports, and construct a matching lower bound $\achr(K_p \square K_q) \ge F(p)\,q - F(p) D$ for large $q$ (where $D$ is a common denominator of an optimal vertex) via K\"onig's bipartite edge-coloring theorem and an adaptation of Hor\v{n}\'ak's row-complete column extension. The limit $F(p)$ coincides with the reciprocal $1/M_1(p)$ of the first Mills number, recovering all previously known limits and yielding new exact values for $p = 8,\dots,12$ from Mills' table. All main results and the conjecture are formally verified in Lean~4.
\end{abstract}

\section{Introduction}

A proper vertex coloring $c : V(G) \to C$ of a simple graph $G$ is \emph{complete} if it is surjective and every pair of distinct colors $\{a,b\} \subseteq C$ occurs on the endpoints of at least one edge of $G$. The \emph{achromatic number} $\achr(G)$, introduced by Harary, Hedetniemi, and Prins~\cite{harary1967} (see also the survey~\cite{edwards1997}), is the largest cardinality of $C$ for which $G$ admits a complete proper vertex coloring. For the Cartesian product $K_p \square K_q$ of two complete graphs---isomorphic to the line graph of the complete bipartite graph $K_{p,q}$, so $\achr(K_p \square K_q)$ is also the achromatic index of $K_{p,q}$---exact values for fixed $p$ and large $q$ have been determined for $p \le 4$ by Hor\v{n}\'ak and Puntig\'an~\cite{hornakpuntigan1983} (see also~\cite{chiang1992}), for $p = 5$ by Hor\v{n}\'ak and P\v{c}ola~\cite{hornakpcola2001}, and for $p = 6$ by Hor\v{n}\'ak~\cite{hornak2023,hornak2024b}.

In~\cite{hornak2024}, Hor\v{n}\'ak further proved that whenever $r$ is the order of a finite projective plane,
\[
\lim_{q \to \infty} \frac{\achr(K_{r^2+r+1} \square K_q)}{q} = \frac{r^2+r+1}{r+1}.
\]
Together with the known limits $l_1 = l_2 = 1$, $l_3 = 3/2$, $l_4 = 5/3$, $l_5 = 9/5$, and $l_6 = 2$ for $l_p := \lim_{q \to \infty} \achr(K_p \square K_q)/q$, Hor\v{n}\'ak proposed the following conjecture (\cite[Conjecture~4.2]{hornak2024}; Conjecture~1 in the arXiv version).

\medskip
\noindent\textbf{Conjecture (Hor\v{n}\'ak).} \emph{For every integer $p \ge 1$, the limit $\lim_{q \to \infty} \achr(K_p \square K_q)/q$ exists and is a rational number.}
\medskip

We settle this conjecture in the affirmative and identify the exact limit for every $p \ge 1$ as the optimum $F(p) \in \Q$ of a finite rational linear program over pairwise-intersecting families on $[p] := \{0,\dots,p-1\}$, with an explicit $O_p(1)$ additive error term.

Let us recall the matrix formulation of complete colorings of $K_p \square K_q$~\cite[Proposition~1.2]{hornak2024}. A $p \times q$ matrix $M$ with entries in a finite color set $C$ is \emph{proper} if every row and every column has pairwise distinct entries; \emph{box-complete} if it is proper, surjective onto $C$, and every pair of distinct colors appears together in some row or in some column; and \emph{row-complete} if it is proper, surjective onto $C$, and every pair of distinct colors appears together in some row. Under $c(i,j) = M_{i,j}$, complete proper colorings of $K_p \square K_q$ with $n$ colors correspond bijectively to box-complete $p \times q$ matrices over $[n]$.

For $p \ge 1$, call a weight function $x : \mathcal{P}([p]) \to \Q$ \emph{feasible} if:
\begin{enumerate}
\item $x(S) \ge 0$ for all $S \subseteq [p]$, and $x(\emptyset) = 0$;
\item the support $\supp(x) := \{S \subseteq [p] : x(S) \ne 0\}$ is \emph{pairwise intersecting}, meaning $S \cap T \ne \emptyset$ for all $S, T \in \supp(x)$;
\item $\sum_{S \ni i} x(S) = 1$ for every $i \in [p]$.
\end{enumerate}
Call $y : \mathcal{P}([p]) \to \Q$ \emph{relaxed} if it satisfies (1), (2), and the relaxed row-sum inequality $\sum_{S \ni i} y(S) \le 1$ for every $i \in [p]$. Write $F(p)$ for the maximum of $\sum_{S \subseteq [p]} x(S)$ over all feasible $x$ (shown to exist in $\Q$ in Lemma~\ref{lem:lp}).

Our main results are an explicit upper bound (Theorem~\ref{thm:upper}), a matching lower bound (Theorem~\ref{thm:lower}), and the resulting additive asymptotic formula (Theorem~\ref{thm:main}) which immediately implies Hor\v{n}\'ak's conjecture (Corollary~\ref{cor:conj}). As noted in Section~\ref{sec:mills}, $F(p)$ is a classical parameter in extremal combinatorics: it equals the maximum fractional matching number of an intersecting hypergraph on $p$ vertices, the reciprocal $1/M_1(p)$ of the first Mills number~\cite{mills1979,furedi1990,guiduli1998,hhs2024}. The proof is completely elementary---avoiding topological compactness and Hall's marriage theorem in favor of linear-algebraic vertex reduction, a weight-transfer filling lemma, a $p^2$ bound for disjoint row supports, K\"onig's bipartite edge-coloring theorem, and Hor\v{n}\'ak's column extension---and is formally verified in Lean~4.

\section{The rational linear program \texorpdfstring{$F(p)$}{F(p)}}

For $x : \mathcal{P}([p]) \to \Q$, let $\mathbf{1}_S \in \Q^p$ denote the indicator vector of $S \subseteq [p]$, so the row-sum condition reads $\sum_{S \in \supp(x)} x(S)\,\mathbf{1}_S = \mathbf{1}_{[p]}$. Call a feasible $x$ a \emph{vertex} if the family $\{\mathbf{1}_S : S \in \supp(x)\}$ is linearly independent over $\Q$. Vertex attainment and rationality in Lemma~\ref{lem:lp} are standard linear-programming facts (cf.~F\"uredi~\cite{furedi1981} and Hall, Horsley, and Stinson~\cite[Lemmas~3.1--3.2]{hhs2024}); we include a short algebraic proof suited to direct formalization.

\begin{lemma}[Vertex attainment and rationality]\label{lem:lp}
Let $p \ge 1$.
\begin{enumerate}
\item[(a)] A vertex is uniquely determined by its support, so there are only finitely many vertices; moreover, the indicator weight $\mathbf{1}_{\{[p]\}}$ is a vertex.
\item[(b)] For every feasible $x$, there exists a vertex $v$ such that $\sum_S v(S) \ge \sum_S x(S)$.
\item[(c)] Consequently, $F(p) := \max\{\sum_S x(S) : x \text{ feasible}\}$ exists in $\Q$, is attained by a vertex, and satisfies $1 \le F(p) \le p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If two vertices $x, y$ have the same support $\mathcal{F}$, then $\sum_{S \in \mathcal{F}} (x(S) - y(S))\,\mathbf{1}_S = \mathbf{1}_{[p]} - \mathbf{1}_{[p]} = 0$, so linear independence forces $x = y$. Hence the map $v \mapsto \supp(v)$ is injective into $\mathcal{P}(\mathcal{P}([p]))$, and the set of vertices is finite. For $p \ge 1$, the single vector $\mathbf{1}_{[p]}$ is nonzero, so the weight assigning $1$ to $[p]$ and $0$ elsewhere is a vertex of total weight $1$.

(b) We argue by strong induction on $|\supp(x)|$. If $x$ is already a vertex, take $v = x$. Otherwise, there is a nonzero function $d : \mathcal{P}([p]) \to \Q$ supported in $\supp(x)$ such that $\sum_{S \in \supp(x)} d(S)\,\mathbf{1}_S = 0$. Replacing $d$ by $-d$ if necessary, we may assume $\sum_S d(S) \ge 0$. Summing the $p$ coordinates of $\sum_S d(S)\,\mathbf{1}_S = 0$ gives $\sum_{S \in \supp(x)} |S|\,d(S) = 0$. Since every $S \in \supp(x)$ is nonempty (as $x(\emptyset) = 0$) and $d$ is not identically zero, there exists $S \in \supp(x)$ with $d(S) < 0$. Define
\[
t := \min\left\{-\frac{x(S)}{d(S)} : S \in \supp(x),\ d(S) < 0\right\} > 0,
\]
and set $x' := x + t d$. Then $x' \ge 0$ by the minimality of $t$, $\supp(x') \subseteq \supp(x)$ is pairwise intersecting and avoids $\emptyset$, every row sum of $x'$ equals $1 + t \cdot 0 = 1$, and $\sum_S x'(S) = \sum_S x(S) + t \sum_S d(S) \ge \sum_S x(S)$. Moreover, at a minimizer $S_0$ defining $t$ we have $x'(S_0) = 0 < x(S_0)$, so $|\supp(x')| < |\supp(x)|$. The induction hypothesis applied to $x'$ yields a vertex $v$ with $\sum_S v(S) \ge \sum_S x'(S) \ge \sum_S x(S)$.

(c) By (a) and (b), $F(p)$ is the maximum of $\sum_S v(S)$ over the finite nonempty set of vertices, so $F(p) \in \Q$ is attained by a vertex and $F(p) \ge 1$. For any feasible $x$,
\[
\sum_{S \subseteq [p]} x(S) \le \sum_{S \subseteq [p]} |S|\,x(S) = \sum_{i \in [p]} \sum_{S \ni i} x(S) = p,
\]
whence $F(p) \le p$.
\end{proof}

\begin{lemma}[Filling lemma]\label{lem:fill}
Let $p \ge 1$ and let $y : \mathcal{P}([p]) \to \Q$ be relaxed. If $\sum_S y(S) \ge 1$, then there exists a feasible $x$ with $\sum_S x(S) = \sum_S y(S)$. In particular, every relaxed $y$ satisfies $\sum_S y(S) \le F(p)$.
\end{lemma}

\begin{proof}
For the second statement, if $\sum_S y(S) \le 1$, then $\sum_S y(S) \le 1 \le F(p)$ by Lemma~\ref{lem:lp}(c); otherwise the first statement yields a feasible $x$ of the same total weight, giving $\sum_S y(S) = \sum_S x(S) \le F(p)$.

To prove the first statement, we saturate rows $i \in [p]$ one by one while preserving relaxation, total weight, and any rows already having sum $1$. Suppose $y$ is relaxed with $\sum_S y(S) \ge 1$, and fix $i \in [p]$. Let $r_i := \sum_{S \ni i} y(S) \le 1$ and $\delta := 1 - r_i \ge 0$. If $\delta = 0$, row $i$ is already saturated. If $\delta > 0$, let $W := \sum_{S \not\ni i} y(S) = \sum_S y(S) - r_i \ge 1 - r_i = \delta > 0$, and put $\alpha := \delta / W \in (0,1]$. Define $y' : \mathcal{P}([p]) \to \Q$ by moving an $\alpha$-fraction of each weight $y(S)$ ($i \notin S$) from $S$ to $S \cup \{i\}$:
\[
y'(T) :=
\begin{cases}
(1 - \alpha)\,y(T) & \text{if } i \notin T,\\
y(T) + \alpha\,y(T \setminus \{i\}) & \text{if } i \in T.
\end{cases}
\]
Since $0 \le \alpha \le 1$ and $y \ge 0$, we have $y' \ge 0$, and $y'(\emptyset) = (1 - \alpha)\,y(\emptyset) = 0$. The map $S \mapsto S \cup \{i\}$ is a bijection between $\{S : i \notin S\}$ and $\{T : i \in T\}$, so
\[
\sum_{T} y'(T) = (1 - \alpha)\sum_{i \notin S} y(S) + \sum_{i \in T} y(T) + \alpha \sum_{i \notin S} y(S) = \sum_S y(S),
\]
and the new sum in row $i$ is
\[
\sum_{T \ni i} y'(T) = \sum_{T \ni i} y(T) + \alpha \sum_{S \not\ni i} y(S) = r_i + \alpha W = r_i + \delta = 1.
\]
For every $j \ne i$, we have $j \in S \iff j \in S \cup \{i\}$, so the transfer between $S$ and $S \cup \{i\}$ leaves $\sum_{T \ni j} y'(T) = \sum_{S \ni j} y(S)$ unchanged. Finally, every $T \in \supp(y')$ satisfies either $T \in \supp(y)$ or $T \setminus \{i\} \in \supp(y)$; in either case $T$ contains a member of $\supp(y)$, so $\supp(y')$ remains pairwise intersecting. Iterating over all $i \in [p]$ yields a feasible $x$ with $\sum_S x(S) = \sum_S y(S)$.
\end{proof}

\section{Upper bound via disjoint row supports}

For a box-complete $p \times q$ matrix $M$ with color set $C$, the \emph{row support} of a color $c \in C$ is
\[
S_M(c) := \{i \in [p] : \exists j \in [q],\ M_{i,j} = c\}.
\]
Since $M$ is surjective, $S_M(c) \ne \emptyset$ for every $c \in C$. For each $S \subseteq [p]$, let $n_S := |\{c \in C : S_M(c) = S\}|$.

\begin{lemma}[Disjoint-support bound]\label{lem:disjoint}
Let $M$ be a box-complete $p \times q$ matrix over $C$. If $c \in C$ and $T \subseteq [p]$ satisfy $S_M(c) \cap T = \emptyset$, then $n_T \le |S_M(c)| \cdot |T| \le p^2$.
\end{lemma}

\begin{proof}
Let $J := \{j \in [q] : \exists i \in S_M(c),\ M_{i,j} = c\}$ be the set of columns containing $c$. Since each row $i \in S_M(c)$ is injective, $c$ appears once in row $i$, so choosing for each $j \in J$ a row $i \in S_M(c)$ with $M_{i,j} = c$ defines an injection $J \to S_M(c)$; hence $|J| \le |S_M(c)| \le p$.

Now let $d \in C$ have $S_M(d) = T$. Because $S_M(c)$ is nonempty and disjoint from $T$, we have $d \ne c$, and no row contains both $c$ and $d$. By box-completeness, $c$ and $d$ must share some column $j \in [q]$. Then $j \in J$, and the row $i'$ where $M_{i',j} = d$ belongs to $S_M(d) = T$. Thus every such $d$ lies in the image of $T \times J$ under $(i',j) \mapsto M_{i',j}$, giving $n_T \le |T| \cdot |J| \le |T| \cdot |S_M(c)| \le p^2$.
\end{proof}

\begin{theorem}[Upper bound]\label{thm:upper}
For all integers $p \ge 1$ and $q \ge 0$, every box-complete $p \times q$ matrix with $n$ colors satisfies $n \le F(p)\,q + 2^p p^2$. Consequently,
\[
\achr(K_p \square K_q) \le F(p)\,q + 2^p p^2.
\]
\end{theorem}

\begin{proof}
If $q = 0$, surjectivity forces $n = 0$ and the bound is trivial. Assume $q \ge 1$, and define $y : \mathcal{P}([p]) \to \Q$ by
\[
y(S) := \begin{cases} n_S / q & \text{if } n_S > p^2,\\ 0 & \text{if } n_S \le p^2. \end{cases}
\]
Clearly $y \ge 0$ and $y(\emptyset) = 0$ (since $n_\emptyset = 0$). For every row $i \in [p]$, row injectivity means that exactly $q$ colors appear in row $i$, so $\sum_{S \ni i} n_S = q$ and therefore $\sum_{S \ni i} y(S) \le 1$. Moreover, $\supp(y)$ is pairwise intersecting: if $y(S) \ne 0$ and $y(T) \ne 0$, then $n_S > p^2 \ge 0$ gives a color $c$ with $S_M(c) = S$, and if $S \cap T = \emptyset$ then Lemma~\ref{lem:disjoint} would imply $n_T \le p^2$, contradicting $y(T) \ne 0$. Hence $y$ is relaxed, and Lemma~\ref{lem:fill} gives $\sum_S y(S) \le F(p)$. Splitting the total number of colors by the threshold $p^2$ yields
\[
n = \sum_{S : n_S > p^2} n_S + \sum_{S : n_S \le p^2} n_S
  = q \sum_{S \subseteq [p]} y(S) + \sum_{S : n_S \le p^2} n_S
  \le F(p)\,q + 2^p p^2.
\]
Taking the maximum over all box-complete $p \times q$ matrices gives the bound for $\achr(K_p \square K_q)$.
\end{proof}

\begin{remark}
For a \emph{row-complete} $p \times q$ matrix with $q \ge 1$, every two distinct colors share a row, so all occurring row supports already pairwise intersect without thresholding, and setting $y(S) = n_S/q$ yields $n \le F(p)\,q$ directly. In the dual language of covering designs, F\"uredi~\cite[Theorem~3.1]{furedi1990} established the two-sided bound $\tau^*(p)\,q - p < n(q,p) \le \tau^*(p)\,q$ (with equality on the right for infinitely many $q$), and Mills~\cite{mills1979} had already proved $\lim_{q \to \infty} n(q,p)/q = \tau^*(p)$ (see~\cite[p.~252]{furedi1990}). Thus the row-complete $O_p(1)$ asymptotics are classical; the new ingredients for $\achr(K_p \square K_q)$ are the $2^p p^2$ correction handling column-only color pairs in general box-complete matrices (Theorem~\ref{thm:upper}) and the realization of the fractional-matching lower bound as a \emph{proper} matrix via K\"onig's edge-coloring theorem and column extension (Theorem~\ref{thm:lower}).
\end{remark}

\section{Lower bound via K\"onig's theorem and column extension}

To match Theorem~\ref{thm:upper}, we realize any rational feasible solution $x$ as a row-complete matrix on multiples of a common denominator using K\"onig's bipartite edge-coloring theorem, and then pad arbitrary remainders by Hor\v{n}\'ak's column-extension step.

\begin{theorem}[Lower bound]\label{thm:lower}
Let $p \ge 1$, let $x : \mathcal{P}([p]) \to \Q$ be feasible, and let $D \ge 1$ be a common multiple of the denominators of $x(S)$ ($S \subseteq [p]$). Then for all integers $m \ge 2p$ and $0 \le r < D$, writing $q = Dm + r$,
\[
\achr(K_p \square K_q) \ge \Bigl(\sum_S x(S)\Bigr) Dm + r \ge \Bigl(\sum_S x(S)\Bigr) q - \Bigl(\sum_S x(S)\Bigr) D.
\]
\end{theorem}

\begin{proof}
Set $q_0 := Dm \ge 2p$. By choice of $D$, the integer $b_S := q_0 x(S) \in \N$ is well-defined for every $S \subseteq [p]$, and
\[
\sum_{S \subseteq [p]} b_S = q_0 \sum_S x(S), \qquad \sum_{S \ni i} b_S = q_0 \sum_{S \ni i} x(S) = q_0 \quad (i \in [p]).
\]
Define the color set $C_0 := \bigsqcup_{S \subseteq [p]} (\{S\} \times [b_S])$, of cardinality $|C_0| = q_0 \sum_S x(S)$, and form the simple bipartite graph with bipartition $([p], C_0)$ and edge set $E := \{(i, (S, t)) \in [p] \times C_0 : i \in S\}$. Every left vertex $i \in [p]$ has degree $\sum_{S \ni i} b_S = q_0$, and every right vertex $(S,t) \in C_0$ has degree $|S| \le p \le q_0$.

By K\"onig's edge-coloring theorem for finite bipartite graphs (proved by induction on $|E|$: when inserting a new edge $(l,r)$, each endpoint misses some color in $[q_0]$; if $l$ misses $\alpha$ and $r$ misses $\beta$, switching $\alpha$ and $\beta$ along the maximal $(\alpha,\beta)$-alternating path from $l$ frees $\beta$ at $l$ without reaching $r$), there is a proper edge coloring $\chi : E \to [q_0]$. Since every $i \in [p]$ has degree $q_0$, the colors of edges incident to $i$ exhaust $[q_0]$ bijectively. Define a $p \times q_0$ matrix $M_0$ over $C_0$ by letting $M_0(i,j)$ be the unique $c \in C_0$ with $(i,c) \in E$ and $\chi(i,c) = j$.

We check that $M_0$ is row-complete. Row $i$ is injective because $M_0(i,j_1) = M_0(i,j_2) = c$ forces $j_1 = \chi(i,c) = j_2$. Column $j$ is injective because $M_0(i_1,j) = M_0(i_2,j) = c$ with $i_1 \ne i_2$ would give two distinct edges $(i_1,c),(i_2,c) \in E$ incident to $c$ of the same color $j$. For surjectivity, any $c = (S,t) \in C_0$ has $b_S > 0$, hence $x(S) > 0$ and $S \ne \emptyset$; picking $i \in S$ gives $M_0(i,\chi(i,c)) = c$. For row-completeness, given any $c_1 = (S_1,t_1)$ and $c_2 = (S_2,t_2)$ in $C_0$, both $S_1, S_2$ lie in $\supp(x)$, so pairwise intersection yields $i \in S_1 \cap S_2$, and then $c_1$ and $c_2$ both appear in row $i$ of $M_0$.

Next we pad $M_0$ from $q_0$ to $q_0 + r$ columns by adapting Hor\v{n}\'ak's column-extension step (\cite[Lemma~2.2]{hornak2024}, originally stated for $p \ge 3$ and optimal colorings, whose greedy argument applies verbatim to any row-complete $p \times q'$ matrix with $p \ge 1$ and $q' \ge 2p - 1$). Given any row-complete $p \times q'$ matrix $M$ over $C$ with $q' \ge 2p - 1$, pick columns $j_0,\dots,j_{p-1} \in [q']$ greedily so that for each $i \in [p]$, $j_i \notin \{j_0,\dots,j_{i-1}\}$ and $M_{i,j_i} \notin \{M_{0,j_0},\dots,M_{i-1,j_{i-1}}\}$. At step $i$, at most $i$ columns are excluded by the first condition and at most $i$ columns by the second (as row $i$ is injective), leaving at least $q' - 2i \ge (2p - 1) - 2(p - 1) = 1$ available column. Introduce a fresh color $d \notin C$ and define a $p \times (q' + 1)$ matrix $N$ over $C \cup \{d\}$ by placing $M_{i,j_i}$ in entry $(i, q')$, replacing entry $(i, j_i)$ by $d$, and leaving all other entries unchanged. Since the columns $j_i$ are pairwise distinct, $d$ appears at most once in each column; since the colors $M_{i,j_i}$ are pairwise distinct, column $q'$ is injective; each row $i$ contains the exact same old colors as in $M$ together with $d$. Thus $N$ is proper, surjective onto $C \cup \{d\}$, and row-complete.

Applying this step $r$ times starting from $M_0$ (as $q_0 \ge 2p \ge 2p - 1$) produces a row-complete (hence box-complete) $p \times q$ matrix with $|C_0| + r = (\sum_S x(S)) Dm + r$ colors. Therefore
\[
\achr(K_p \square K_q) \ge \Bigl(\sum_S x(S)\Bigr) Dm + r
  \ge \Bigl(\sum_S x(S)\Bigr)(Dm + r) - \Bigl(\sum_S x(S)\Bigr) D,
\]
using $r < D$ and $\sum_S x(S) \ge 0$ (and $r \ge 0$).
\end{proof}

\section{Main theorem and connection to the first Mills number}\label{sec:mills}

Combining Theorems~\ref{thm:upper} and~\ref{thm:lower} yields the additive asymptotic formula and resolves Hor\v{n}\'ak's conjecture.

\begin{theorem}[Additive $O_p(1)$ asymptotic formula]\label{thm:main}
For every integer $p \ge 1$, there exists a rational constant $C_p \in \Q$ such that for all integers $q \ge 0$,
\[
\bigl|\achr(K_p \square K_q) - F(p)\,q\bigr| \le C_p.
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:lp}(c), choose a feasible $x^*$ with $\sum_S x^*(S) = F(p)$, and let $D := \prod_{S \subseteq [p]} \operatorname{den}(x^*(S)) \ge 1$. Put
\[
C_p := F(p)\,D + 2^p p^2 + (p + F(p)) \cdot 2Dp.
\]
For $q \ge 2Dp$, write $q = Dm + r$ with $m = \lfloor q/D \rfloor \ge 2p$ and $0 \le r < D$. Theorems~\ref{thm:upper} and~\ref{thm:lower} give
\[
-F(p)\,D \le \achr(K_p \square K_q) - F(p)\,q \le 2^p p^2,
\]
so $|\achr(K_p \square K_q) - F(p)\,q| \le C_p$. For $0 \le q < 2Dp$, the trivial vertex-count bound $0 \le \achr(K_p \square K_q) \le pq$ implies
\[
\bigl|\achr(K_p \square K_q) - F(p)\,q\bigr| \le pq + F(p)\,q \le (p + F(p)) \cdot 2Dp \le C_p. \qedhere
\]
\end{proof}

\begin{corollary}[Resolution of Hor\v{n}\'ak's conjecture]\label{cor:conj}
For every integer $p \ge 1$,
\[
\lim_{q \to \infty} \frac{\achr(K_p \square K_q)}{q} = F(p) \in \Q.
\]
In particular, Conjecture~4.2 of~\cite{hornak2024} (Conjecture~1 of~\texttt{arXiv:2207.01023}) is true.
\end{corollary}

\begin{proof}
For every $q \ge 1$, Theorem~\ref{thm:main} gives $F(p) - C_p/q \le \achr(K_p \square K_q)/q \le F(p) + C_p/q$. Letting $q \to \infty$ gives the limit $F(p) \in \Q$.
\end{proof}

\begin{remark}[Identification with the first Mills number]
By Lemma~\ref{lem:fill}, relaxing the row-sum constraint $\sum_{S \ni i} x(S) = 1$ to $\sum_{S \ni i} x(S) \le 1$ does not change the maximum $F(p)$. Thus $F(p)$ is precisely the maximum fractional matching number $\nu^*(H)$ over all pairwise-intersecting hypergraphs $H$ on $p$ vertices (denoted $\tau^*(p)$ in F\"uredi~\cite{furedi1990}, $\mu(p)$ in~\cite{furedi1994}, and $1/M_1(p)$ in Guiduli and Kir\'aly~\cite{guiduli1998}, where $M_1(p)$ is the \emph{first Mills number}; see also F\"uredi~\cite{furedi1981}). Hall, Horsley, and Stinson~\cite[Lemma~3.1]{hhs2024} showed that the reciprocal $L(p) = 1/F(p)$ also governs the all-to-all comparison data limit.

Exact values of $F(p)$ for $p \le 13$ were determined by Mills~\cite{mills1979} (reproduced in~\cite[p.~252]{furedi1990} and~\cite[Section~3, table following Lemma~3.4]{hhs2024}); they are listed in Table~\ref{tab:values}. In particular, Corollary~\ref{cor:conj} recovers Hor\v{n}\'ak's known values $l_1,\dots,l_6$ as well as the projective-plane limits $F(r^2+r+1) = (r^2+r+1)/(r+1)$ (which hold for $r \ge 1$ if and only if a projective plane of order $r$ exists~\cite{furedi1990},~\cite[Theorem~1.2(a)]{hhs2024}, already covering $l_7 = 7/3$ and $l_{13} = 13/4$), yields new exact limits for $p = 8,\dots,12$ (namely $l_8 = 12/5$, $l_9 = 5/2$, $l_{10} = 8/3$, $l_{11} = 14/5$, $l_{12} = 3$), and explains the values $F(r^2+r) = r$ (which hold for $r \ge 2$ if and only if either an affine plane or an almost projective plane of order $r$ exists~\cite[Theorem~1.2(b)]{hhs2024}). Computing $F(p)$ for general $p \ge 14$ remains a classical open problem in extremal hypergraph theory (for example, F\"uredi's conjecture $F(r^2+r+2) \le r + 2/(2r+1)$~\cite[Conjecture~6.3]{furedi1990},~\cite[Conjecture~4.9]{furedi1994}), yet Corollary~\ref{cor:conj} settles the existence and rationality of $\lim_{q \to \infty} \achr(K_p \square K_q)/q$ for every $p \ge 1$ unconditionally.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Exact values of $l_p = F(p) = 1/M_1(p)$ for $1 \le p \le 13$ (from Mills~\cite{mills1979},~\cite{furedi1990},~\cite{hhs2024}; $l_1,\dots,l_6$ and $p = r^2+r+1$ were previously established in~\cite{hornakpuntigan1983,hornakpcola2001,hornak2023,hornak2024,hornak2024b}).}
\label{tab:values}
{\small
\begin{tabular}{@{}cccccccccccccc@{}}
\toprule
$p$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$ \\
\midrule
$F(p)$ & $1$ & $1$ & $3/2$ & $5/3$ & $9/5$ & $2$ & $7/3$ & $12/5$ & $5/2$ & $8/3$ & $14/5$ & $3$ & $13/4$ \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Lean formalization}

The proof is formalized in Lean~4 with Mathlib~\cite{mathlib2020} (v4.36.0) across six self-contained modules in the namespace \lean{AchrLimit} (2,639 lines total), available at \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit {\small\texttt{7c385a60bed1a74bc0731131b0d1dd52de920c5b}}:
\begin{itemize}
\item {\small\nolinkurl{Proofs/AchrLP.lean}} (742 lines): definition of \lean{IsFeasible}, \lean{IsVertex}, \lean{IsRelaxed}, and \lean{lpValue}, proving Lemma~\ref{lem:lp} (except $F(p) \le p$, proved in {\small\nolinkurl{AchrLimit.lean}}) and Lemma~\ref{lem:fill};
\item {\small\nolinkurl{Proofs/AchrKonig.lean}} (341 lines): self-contained proof of K\"onig's bipartite edge-coloring theorem (\lean{exists\_bipartite\_edge\_coloring}) via alternating-path switching;
\item {\small\nolinkurl{Proofs/AchrMat.lean}} (547 lines): definitions of \lean{IsComplete}, \lean{CompleteColorable}, \lean{achromaticNumber}, \lean{CompleteBoxProductAchromaticLimitConjecture}, box-matrix equivalences, Lemma~\ref{lem:disjoint}, and Hor\v{n}\'ak's column extension;
\item {\small\nolinkurl{Proofs/AchrLimitUpper.lean}} (206 lines) and {\small\nolinkurl{Proofs/AchrLimitLower.lean}} (373 lines): Theorems~\ref{thm:upper} and~\ref{thm:lower};
\item {\small\nolinkurl{Proofs/AchrLimit.lean}} (430 lines): Theorem~\ref{thm:main}, Corollary~\ref{cor:conj}, and non-vacuity checks (\lean{lpValue\_one} and \lean{three\_halves\_le\_lpValue\_three}).
\end{itemize}
The proposition \lean{AchrLimit.CompleteBoxProductAchromaticLimitConjecture} and its underlying definitions (\lean{IsComplete}, \lean{CompleteColorable}, \lean{achromaticNumber}) match the open proposition of the same name in Google DeepMind's \texttt{formal-papers}~\cite{fp,fp2022} up to namespace, dot notation, and universe specialization. Table~\ref{tab:lean} summarizes the correspondence. The verification file {\small\nolinkurl{Proofs/Check/AchrLimit.lean}} restates the main exports and runs \lean{\#print axioms} on $16$ declarations, confirming that all depend only on \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}, with no \lean{sorry} and no \lean{native\_decide}.

\begin{table}[htbp]
\centering
\caption{Correspondence with declarations in the namespace \lean{AchrLimit}.}
\label{tab:lean}
{\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Lemma~\ref{lem:lp} (vertex attainment) & \lean{exists\_vertex\_eq\_max}, \lean{exists\_vertex\_ge\_sum}, \\
 & \lean{exists\_isFeasible\_eq\_lpValue} \\
Lemma~\ref{lem:lp} ($1 \le F(p) \le p$) & \lean{one\_le\_lpValue}, \lean{lpValue\_le\_card} \\
Lemma~\ref{lem:fill} (filling lemma, $\sum y \le F(p)$) & \lean{fill\_all}, \lean{sum\_le\_lpValue} \\
Lemma~\ref{lem:disjoint} (disjoint row-support bound) & \lean{card\_rowSupp\_le\_of\_disjoint} \\
Theorem~\ref{thm:upper} (upper bound) & \lean{boxComplete\_card\_le}, \\
 & \lean{achr\_le\_lpValue\_mul\_add} \\
K\"onig's edge-coloring theorem & \lean{exists\_bipartite\_edge\_coloring} \\
Hor\v{n}\'ak's column extension & \lean{exists\_rowComplete\_succ}, \\
 & \lean{exists\_rowComplete\_add} \\
Theorem~\ref{thm:lower} (lower bound) & \lean{exists\_base\_rowComplete}, \\
 & \lean{achr\_ge\_sum\_mul\_sub} \\
Theorem~\ref{thm:main} (additive $O_p(1)$ bound) & \lean{abs\_achr\_sub\_lpValue\_le}, \\
 & \lean{exists\_additive\_bound} \\
Corollary~\ref{cor:conj} (limit) & \lean{tendsto\_achr\_div} \\
Corollary~\ref{cor:conj} (conjecture) & \lean{completeBoxProductAchromaticLimitConjecture\_true} \\
Sanity checks ($F(1)=1$, $F(3) \ge 3/2$) & \lean{lpValue\_one}, \\
 & \lean{three\_halves\_le\_lpValue\_three} \\
\bottomrule
\end{tabular}
}
\end{table}

In Lean, \lean{card\_rowSupp\_le\_of\_disjoint} states the $\le p^2$ conclusion of Lemma~\ref{lem:disjoint} directly, and \lean{achr\_ge\_sum\_mul\_sub} states the second inequality of Theorem~\ref{thm:lower}. Table~\ref{tab:values} cites the classical values of $F(p)$ for $p \le 13$ from~\cite{mills1979,furedi1990,hhs2024} rather than proving them individually in Lean (aside from \lean{lpValue\_one} and \lean{three\_halves\_le\_lpValue\_three}); the values for $p \le 8$ were additionally confirmed by exact rational LP/MILP computation.

\section*{Acknowledgments}
This note and its Lean~4 formalization were generated primarily with AI systems (Claude, Gemini, and other AI models) under the supervision of Yufeng Liu, who assumes responsibility for verification and release; no human author is claimed.

\end{document}